\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Cantor-Bendixson ranks of convolutions on abelian groups},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\rk}{\rho}
\newcommand{\ot}{\operatorname{ot}}
\newcommand{\topp}{\operatorname{top}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\spec}{\operatorname{spec}}

\begin{document}
\title[Cantor--Bendixson ranks of convolutions]{Cantor--Bendixson ranks of convolutions on abelian groups}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the arguments, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex developed the initial results on sums of compact sets, positive coefficients and shifts.
Anthropic's Claude treated arbitrary coefficients and generalized power series and wrote the first manuscript.
Codex reviewed the proofs, revised the text and obtained the results on torsion, annihilators and almost periodic sequences.
Both systems searched the literature.
The proofs have not been independently refereed.}

\begin{abstract}
    We study convolution algebras on Hausdorff abelian groups in characteristic zero, assuming compact scattered supports.
    For each $f$ there is a finite subgroup such that, in each character component over a splitting field, the Cantor--Bendixson height of $f*g$ is the natural sum of the corresponding heights of $f$ and $g$ for every $g$.
    In particular, the annihilator of $f$ is generated by a finitely supported idempotent.
    For a Bohr almost periodic sequence with countable closed spectrum, a single modulus determines the spectral heights of all arithmetic subsequences and the largest periodic subset of the zero set.
    Using ideas of Berarducci and Helminen, we also give a short proof of Berarducci's multiplicativity theorem for generalized power series and the irreducibility of Conway's series.
\end{abstract}

\subjclass[2020]{Primary 43A10; Secondary 03E10, 13F25, 42A75, 43A60, 54G12}
\keywords{Cantor--Bendixson rank, convolution algebra, natural sum of ordinals, torsion subgroup, almost periodic sequence, generalized power series, order value}
\maketitle

\section{Introduction}

Cancellation in a convolution can remove many points of the sum of the supports without lowering the largest Cantor--Bendixson rank.
For example, the missing exponents in a product of two generalized power series can have the same order type as the whole sum of the supports \cite[Example 2.3]{FoLaLiMa2024}.
We ask how much of the rank survives in a convolution, and what happens when the underlying group has torsion.

One consequence concerns the zeros of a Bohr almost periodic sequence $a$ on $\Z$.
Assume that the closure of its set of frequencies is countable.
There is an integer $N$ depending only on $a$ such that every two-sided arithmetic progression of zeros of $a$ is covered by residue classes modulo $N$ on which $a$ vanishes identically.
More generally, if $ab=0$ for another such sequence $b$, then on each class modulo $N$ at least one of the two sequences vanishes identically.
The same $N$ gives a rank formula for every product $ab$.

Our starting point is a theorem on generalized power series.
Let $K$ be a field of characteristic zero.
Let $K((\R^{\le0}))$ be the ring of generalized power series $b=\sum_x b_xt^x$ with well-ordered support $\supp b\subset(-\infty,0]$.
Conway proposed $1+\sum_{n\ge1}t^{-1/n}$ as a candidate for an irreducible element, in the closely related ring of omnific integers.
Berarducci \cite{Ber2000} proved that it is irreducible in both rings.
His main tool is the \emph{order value} $v_J$.
Let $J$ be the ideal of the series $b$ such that $\supp b\subset(-\infty,x]$ for some $x<0$.
Then $v_J(b)=0$ for $b\in J$, $v_J(b)=1$ for $b\in(J+K)\setminus J$, and
$$
    v_J(b)=\min\{\ot(c):c-b\in J+K\}
$$
in the remaining cases, where $\ot(c)$ is the order type of $\supp c$.

\begin{theorem}[Berarducci {\cite[Theorem 9.7]{Ber2000}}]\label{thm:ber}
    We have $v_J(bc)=v_J(b)\odot v_J(c)$ for all $b,c\in K((\R^{\le0}))$, where $\odot$ is the natural product of ordinals.
\end{theorem}

L'Innocente and Mantova \cite[Theorem 1.3 and the preceding paragraph]{LiMa2017} single this out as the difficult step in Berarducci's work.
It is the basis of later work on factorization of generalized power series \cite{Pit2001,Pit2002,LiMa2017,LiMa2024,FoLaLiMa2024,La2026Hahn}.
In particular, L'Innocente and Mantova \cite[Proposition 3.4.3]{LiMa2024} used a consequence of it to show that the \emph{degree}, the largest $\alpha$ with $\omega^\alpha\le\ot(b)$ for $b\ne0$, satisfies
$$
    \deg(bc)=\deg(b)\oplus\deg(c),
$$
for nonzero $b,c$, where $\oplus$ is the natural sum.

We give short proofs of the two formulas.
The idea is to forget the order of the exponents and to use only their topology.
The closure of a bounded well-ordered subset of $\R$ is a countable compact set.
For $b\notin J$ we have $v_J(b)=\omega^\rho$, where $\rho$ is the Cantor--Bendixson rank of $0$ in the closure of $\supp b$.
Therefore Theorem \ref{thm:ber} says that this rank is additive with respect to $\oplus$.
In this form the statement makes sense in any Hausdorff abelian topological group, and the proof becomes shorter.
Its relation to the original proof is described in Section \ref{ssec:ber}.

\subsection{Main results}
Let $G$ be a Hausdorff abelian topological group.
For a function $f:G\to K$ let $S(f)$ be the closure of $\{x:f(x)\ne0\}$.
Throughout the paper $\A$ is an admissible convolution algebra in the sense of Definition \ref{def:adm}.
In particular, for every $f\in\A$ the set $S(f)$ is compact and scattered, and we may translate $f$ and restrict it to relatively clopen subsets of $S(f)$.
The main examples are the following.
\begin{enumerate}
    \item[(E1)] $K=\C$ and $\A$ consists of all $f\in\ell^1(G)$ with compact scattered $S(f)$.
    \item[(E2)] $K$ is a complete non-archimedean valued field of characteristic zero, and $\A$ consists of all functions $f\in c_0(G,K)$ with compact scattered $S(f)$.
    \item[(E3)] $G=\R$, $K$ is any field of characteristic zero, and $\A$ consists of all generalized power series with well-ordered support bounded from above.
\end{enumerate}

For a compact scattered set $A\ne\emptyset$ let $\rk_A(x)$ be the Cantor--Bendixson rank of $x\in A$, starting at zero for isolated points.
We call the largest rank $h(A)$ the height of $A$ and denote by $\topp A$ the finite set of points of this rank.
We write $\rk_f=\rk_{S(f)}$, $h(f)=h(S(f))$ and $\topp f=\topp S(f)$.

\begin{theorem}\label{thm:point}
    Let $f,g\in\A$ and $z\in G$.
    Then
    \begin{equation}\label{eq:upper}
        \rk_{f*g}(z)\le\max\{\rk_f(x)\oplus\rk_g(y):x\in S(f),\ y\in S(g),\ x+y=z\}
    \end{equation}
    if $z\in S(f*g)$.
    If $z\in S(f)+S(g)$ and the maximum is attained at only one pair $(x,y)$, then $z\in S(f*g)$ and equality holds in \eqref{eq:upper}.
\end{theorem}

\begin{theorem}\label{thm:global}
    If $G$ is torsion-free, then $f*g\ne0$ and
    $$
        h(f*g)=h(f)\oplus h(g)
    $$
    for all nonzero $f,g\in\A$.
    If $G=\R$, then moreover $\min\topp(f*g)=\min\topp f+\min\topp g$, and the same holds for $\max$.
\end{theorem}

In the presence of torsion even two nonzero functions of finite support may have zero product.
Our main result reduces all losses of height to a finite group which depends on just one of the factors.

Let $H$ be a finite subgroup of $G$ and let $\widehat H$ consist of its characters with values in an algebraic closure $\overline K$ of $K$.
Put $T_uf(x)=f(x+u)$ and
$$
    P_\chi f=\frac{1}{|H|}\sum_{u\in H}\chi(u)^{-1}T_uf
    \qquad(\chi\in\widehat H).
$$
We take products of these functions by extending scalars.
Set $h(0)=-1$ and use the convention $(-1)\oplus\xi=\xi\oplus(-1)=-1$, including $\xi=-1$.

\begin{theorem}\label{thm:finite}
    For every $f\in\A$ there is a finite subgroup $H_f$ of $G$ such that for every finite subgroup $H\supseteq H_f$, every $\chi\in\widehat H$ and every $g\in\A$,
    $$
        h(P_\chi(f*g))=h(P_\chi f)\oplus h(P_\chi g).
    $$
    Consequently
    $$
        h(f*g)=\max_{\chi\in\widehat H}
        \big(h(P_\chi f)\oplus h(P_\chi g)\big).
    $$
    There is an idempotent $e\in\A$ supported on $H_f$ such that
    $$
        f*g=0\quad\Longleftrightarrow\quad e*g=g.
    $$
\end{theorem}

For example, the height of every positive power is given by the expected natural sum even when $G$ is a torsion group.
The subgroup in Theorem \ref{thm:finite} need not contain all torsion differences in $S(f)$.
We first separate the finitely many points of highest rank.
Only components of strictly smaller height can require a further separation.

\subsection{Relation to the proof of Berarducci}\label{ssec:ber}
Two steps of our proof of Theorem \ref{thm:lead} are already in \cite{Ber2000}.
The first one is that the passage to the germ at a point $v$ near $0$ acts on products like a derivation, up to terms of small value.
This is \cite[Lemma 7.7]{Ber2000}, and Lemma \ref{lem:leibniz} is its analogue.
The choice of points of rank $\alpha^-$ corresponds to the set $X(b)$ in \cite[Definition 6.6]{Ber2000}.
The second step is to multiply the resulting relation by a factor which is not moved in its main term, so that the original product appears again.
Berarducci calls it the crucial idea of the whole proof, see \cite[Section 2 and Lemma 8.2]{Ber2000}, and we use it in the proof of Theorem \ref{thm:lead}.

The differences are the following.
Berarducci works with truncations and order types on the real line, and he needs a convolution formula for germs, the principal and residual parts of $v_J$, and an induction on an ordinal complexity of formal products $b_0^{k_0}\cdots b_n^{k_n}$.
We use restrictions to clopen sets and Cantor--Bendixson ranks, which do not require an order.
We put the terms of small value equal to zero by passing to the classes $A_\alpha$ of Section \ref{sec:lead}, and we replace the induction by a minimal choice of an element annihilated by a power of a given one.
Corollary \ref{cor:irr} is also close to the original.
For $G=\R$ the point $\min\topp f$ is the critical point of \cite[Definition 10.2]{Ber2000}, and \cite[Lemma 10.4]{Ber2000} corresponds to the second part of Theorem \ref{thm:global}.
The first version of our proof was written before we had read the full text of \cite{Ber2000}.

Pitteloud \cite{Pit2002} studied other ordered groups $G$ by the same method.
He proved that $v_J$ is multiplicative on the subring of those series in $K((G^{\le0}))$ whose supports have all their limit points in the Cauchy completion of $G$, and he refers to \cite{Ber2000} for the details of the induction.
This result is also a special case of our theorem, see Corollary \ref{cor:pit}.
For all series over a densely ordered group he proved a weaker lower bound for $v_J(bc)$, which implies that $J$ is prime, and he announced that multiplicativity fails for many groups.
These facts are not covered by our method, in which the closures of supports must be compact.

\subsection{Relation to the work of Helminen}\label{ssec:he}
Helminen \cite{He2026} considers entire functions of exponential type whose Borel transform extends holomorphically off a countable compact subset of $\C$.
He proves that the rank of the smallest such set is additive for products, and he obtains strong results on differential transcendence.
For $H(z)=\sum_xa_xe^{xz}$ with $\sum|a_x|<\infty$ and $S(a)$ countable and compact in $\C$, the smallest carrier is $S(a)$.
Indeed, the Borel transform is $\sum_x a_x/(s-x)$ off $S(a)$, by the expansion at infinity and normal convergence.
Every isolated point of $S(a)$ is a pole, and these points are dense in $S(a)$.
A competing countable compact carrier must contain each pole since the complement of the union of the carriers is connected.
Thus \cite[Theorem 3]{He2026} includes the height formula for (E1) on $\R$ and $\C$.
The analytic setting of that paper also allows isolated essential singularities.

The overlap extends to the proof.
For countable compact subsets of $\C$ the sum formula is \cite[Lemma 4]{He2026}.
Our unique-pair assertion follows here from the local product formula and the absence of zero divisors in \cite[Lemma 5 and Theorem 8]{He2026}.
The choice of a common point, the product rule and the minimal annihilator argument in Section \ref{sec:lead} are adaptations of \cite[Lemmas 6 and 7 and Theorem 8]{He2026}.
The first version used a separate choice for each factor and already minimized over annihilators of powers.
It was written after \cite{He2026} was posted, and we claim no priority for this argument.

Our local argument needs neither metrizability nor an order, and works over non-archimedean fields as well.
For the decomposition at points of highest rank compare \cite[Proposition 5.3.1]{LiMa2024} on principal series.
Theorem \ref{thm:finite} requires a further step because translations can cancel all points of highest rank.
On the circle, sums of translates weighted by roots of unity also occur in the Titchmarsh theorem of Komech and Komech \cite[Theorems 1 and 3]{KoKo2013} on endpoints of supporting arcs of distributions.
Their hypotheses restrict the arc lengths.
Here the finite subgroup is chosen from the ranks of the support, with no restriction on its diameter.

\section{Ranks and sums of sets}

\subsection{Ordinals}
Each ordinal $\alpha>0$ has a unique Cantor normal form $\alpha=\omega^{\delta_1}+\dots+\omega^{\delta_k}$ with $\delta_1\ge\dots\ge\delta_k$.
We put $e(\alpha)=\delta_k$ and $\alpha^-=\omega^{\delta_1}+\dots+\omega^{\delta_{k-1}}$.
The natural sum $\alpha\oplus\beta$ is obtained by merging the two normal forms.
It is commutative, associative, and strictly increasing in each variable, and
\begin{equation}\label{eq:rec}
    \alpha\oplus\beta=\sup\big(\{(\alpha'\oplus\beta)+1:\alpha'<\alpha\}\cup\{(\alpha\oplus\beta')+1:\beta'<\beta\}\big).
\end{equation}
We have $\alpha=\alpha^-+\omega^{e(\alpha)}=\alpha^-\oplus\omega^{e(\alpha)}$, and if $\eta<\omega^{e(\alpha)}$, then $\alpha^-+\eta=\alpha^-\oplus\eta$.
In particular, for every $\xi<\alpha$ there is $\eta<\omega^{e(\alpha)}$ with $\xi\le\alpha^-\oplus\eta$.
Ordinals smaller than $\omega^\delta$ are closed under $\oplus$.
The natural product of ordinals satisfies $\omega^\alpha\odot\omega^\beta=\omega^{\alpha\oplus\beta}$.

\begin{lemma}\label{lem:ord}
    Let $\xi_i\le\alpha_i$ for $i=1,\dots,N$, let $\gamma=\alpha_1\oplus\dots\oplus\alpha_N>0$ and let $I=\{i:\xi_i<\alpha_i\}$.
    Then $e(\gamma)$ is the least of the numbers $e(\alpha_i)$, $\alpha_i>0$.
    If $|I|\ge2$, or if $I=\{i\}$ and $e(\alpha_i)>e(\gamma)$, then $\xi_1\oplus\dots\oplus\xi_N<\gamma^-$.
\end{lemma}

\begin{proof}
    The first assertion is clear.
    Let $\delta=e(\gamma)$ and $\xi=\bigoplus\xi_i$.
    It is enough to show that $\xi\oplus\omega^\delta<\gamma=\gamma^-\oplus\omega^\delta$.
    For $i\in I$ choose $\eta_i<\omega^{e(\alpha_i)}$ with $\xi_i\le\alpha_i^-\oplus\eta_i$.

    Let $i,j\in I$ be distinct with $e(\alpha_i)\ge e(\alpha_j)$.
    Then $\eta_i\oplus\eta_j<\omega^{e(\alpha_i)}$ and $\omega^\delta\le\omega^{e(\alpha_j)}$, so
    $$
        \xi_i\oplus\xi_j\oplus\omega^\delta<\alpha_i^-\oplus\alpha_j^-\oplus\omega^{e(\alpha_i)}\oplus\omega^{e(\alpha_j)}=\alpha_i\oplus\alpha_j .
    $$
    If $I=\{i\}$ and $e(\alpha_i)>\delta$, then $\eta_i\oplus\omega^\delta<\omega^{e(\alpha_i)}$ and $\xi_i\oplus\omega^\delta<\alpha_i$.
    In both cases we add the remaining $\xi_k\le\alpha_k$.
\end{proof}

\subsection{Ranks}
For a compact Hausdorff space $A$ let $A^{(0)}=A$, let $A^{(\xi+1)}$ be the set of nonisolated points of $A^{(\xi)}$, and let $A^{(\lambda)}=\bigcap_{\xi<\lambda}A^{(\xi)}$ for limit $\lambda$.
The space $A$ is scattered if $A^{(\xi)}=\emptyset$ for some $\xi$.
Then $\rk_A(x)$ is the largest $\xi$ with $x\in A^{(\xi)}$.
By compactness, for $A\ne\emptyset$ there is a largest rank $h(A)$, and it is attained at finitely many points.
Compact scattered spaces are zero-dimensional.
We use the following simple facts.
Every $x\in A$ has a neighborhood in which all other points have rank smaller than $\rk_A(x)$.
If $B\subset A$ is closed, then $\rk_B\le\rk_A$ on $B$, with equality if $B$ is clopen.
For a finite union of compact scattered sets, each derivative is the union of the corresponding derivatives, by induction and nestedness at limit stages.
Thus at each point the rank is the maximum of its ranks in the sets containing it.
Finally, $(A^{(\xi)})^{(\eta)}=A^{(\xi+\eta)}$.

To avoid exceptions we put $\rk_A(x)=-1$ for $x\notin A$, and $-1<\xi$ for all ordinals $\xi$.

\begin{proposition}\label{prop:sum}
    Let $A_1,\dots,A_N$ be compact scattered subsets of $G$ and let $B\subset A_1\times\dots\times A_N$ be closed.
    Put $r(x)=\rk_{A_1}(x_1)\oplus\dots\oplus\rk_{A_N}(x_N)$.
    Then $s(B)=\{x_1+\dots+x_N:x\in B\}$ is compact and scattered, and
    \begin{equation}\label{eq:sB}
        \rk_{s(B)}(z)\le\max\{r(x):x\in B,\ x_1+\dots+x_N=z\},\qquad z\in s(B).
    \end{equation}
    If $B=A_1\times\dots\times A_N$, then equality holds.
\end{proposition}

\begin{proof}
    Every $x$ has a neighborhood in which $r<r(x)$ except at $x$, because $\oplus$ is strictly increasing.
    Hence the sets $\{x\in B:r(x)\ge\xi\}$ are closed.
    The maximum in \eqref{eq:sB} exists by compactness of the fiber.
    Indeed, the closed sets $\{r\ge r(x)\}$ indexed by points $x$ of the fiber have the finite intersection property on it.

    We show by induction on $\xi$ that if $z\in s(B)^{(\xi)}$, then the fiber of $z$ contains $x$ with $r(x)\ge\xi$.
    This is clear for $\xi=0$, and for limit $\xi$ it follows by compactness as above.
    Let $z\in s(B)^{(\xi+1)}$.
    There is a net of points $z_i\ne z$ in $s(B)^{(\xi)}$ converging to $z$.
    Choose $x^i$ in the fiber of $z_i$ with $r(x^i)\ge\xi$.
    A subnet converges to some $x\in B$ in the fiber of $z$, and $x^i\ne x$.
    So $r(x)>r(x^i)\ge\xi$ for some $i$.
    This proves \eqref{eq:sB}, and since $r$ is bounded, $s(B)$ is scattered.

    For the converse we may assume that $N=2$, by induction and by associativity of $\oplus$.
    Let $x\in A_1$ and $y\in A_2$ have ranks $\alpha$ and $\beta$.
    We show by induction on $\alpha\oplus\beta$ that $\rk_{A_1+A_2}(x+y)\ge\alpha\oplus\beta$.
    Let $\alpha'<\alpha$.
    In every neighborhood of $x$ there is $x'\ne x$ with $\alpha'\le\rk_{A_1}(x')<\alpha$.
    The points $x'+y$ are different from $x+y$, and by induction they have rank at least $\alpha'\oplus\beta$.
    Hence $x+y$ has rank at least $(\alpha'\oplus\beta)+1$.
    The same argument works in the second variable, and we use \eqref{eq:rec}.
\end{proof}

In particular $h(A+B)=h(A)\oplus h(B)$ for nonempty compact scattered sets.
For cartesian products such a formula is well known, see \cite{Mil2011}.
For sums of countable compact subsets of $\C$ the proposition is \cite[Lemma 4]{He2026}.

\section{Leading classes}\label{sec:lead}

\begin{definition}\label{def:adm}
    A $K$-vector space $\A$ of functions $f:G\to K$, with a bilinear, commutative and associative product $*$, is \emph{admissible} if the following conditions hold for all $f,g\in\A$ and $v\in G$.
    \begin{enumerate}
        \item[(A1)] The set $S(f)$ is compact and scattered.
        \item[(A2)] If $E\subset S(f)$ is clopen in $S(f)$, then $f1_E\in\A$.
            The translate $T_vf$ belongs to $\A$ and $T_v(f*g)=(T_vf)*g$.
        \item[(A3)] $S(f*g)\subset S(f)+S(g)$.
        \item[(A4)] The characteristic function of $\{0\}$ belongs to $\A$ and is the unit of $\A$.
    \end{enumerate}
\end{definition}

In (E1)--(E3) the product is $(f*g)(z)=\sum_{x+y=z}f(x)g(y)$.
In (E1) absolute convergence gives associativity, and Proposition \ref{prop:sum} gives (A1) for the product.
In (E2) only finitely many of the terms $f(x)g(y)$ on $G^2$ have absolute value above any given positive threshold, since both factors are bounded and vanish at infinity.
Completeness and the ultrametric inequality give unconditional summability and $f*g\in c_0(G,K)$.
The same argument for triples gives associativity.
In (E3) the sums are finite, since infinitely many pairs over the same point would give an increasing sequence in one support and a decreasing sequence in the other.
The sum of two well-ordered supports is well-ordered, as any sequence in either support has a nondecreasing subsequence.
The closure of a well-ordered bounded set $W\subset\R$ is well-ordered, since a strictly decreasing sequence in the closure would give such a sequence in $W$.
In a nonempty closed subset of a compact well-ordered set in $\R$ the least element is isolated.
Hence $S(f)$ is compact and scattered.

Note that $S(f1_E)=E$ in (A2).
All products of functions in what follows are convolutions unless specified otherwise.
In particular $f^0$ is the unit.
For an ordinal $\alpha$ let
$$
    \F_\alpha=\{f\in\A:\rk_f(0)\le\alpha,\ \rk_f(x)<\alpha\text{ for }x\ne0\}
$$
and
$$
    \F_{<\alpha}=\{f\in\A:\rk_f(x)<\alpha\text{ for all }x\}.
$$
These are linear spaces.
Let $A_\alpha=\F_\alpha/\F_{<\alpha}$ and let $[f]=[f]_\alpha$ be the class of $f\in\F_\alpha$.
Thus $[f]\ne0$ if and only if $\rk_f(0)=\alpha$.
By (A3), Proposition \ref{prop:sum} and strict monotonicity of $\oplus$,
$$
    \F_\alpha*\F_\beta\subset\F_{\alpha\oplus\beta},\qquad \F_{<\alpha}*\F_\beta\subset\F_{<\alpha\oplus\beta}.
$$
So we have a commutative and associative product $A_\alpha\times A_\beta\to A_{\alpha\oplus\beta}$, $[f][g]=[f*g]$.
The space $A_0$ consists of multiples of the class of the unit.
We view the $A_\alpha$ as the homogeneous components of their direct sum, with this product.
Only a set of grades occurs since the ranks are taken on subsets of $G$.

\begin{theorem}\label{thm:lead}
    If $x\in A_\alpha$ and $y\in A_\beta$ are nonzero, then $xy\ne0$.
\end{theorem}

The proof is based on a kind of derivation, as in \cite{Ber2000}.
We look at a product near a point $v\ne0$ whose rank is slightly smaller than the rank of $0$.
Such a point can be reached only by moving one factor.
For generalized power series the following lemma corresponds to \cite[Lemma 7.7]{Ber2000}.

\begin{lemma}\label{lem:leibniz}
    Let $f_i\in\F_{\alpha_i}$, $i=1,\dots,N$, let $\gamma=\alpha_1\oplus\dots\oplus\alpha_N>0$ and $v\ne0$.
    For each $i$ let $E_i$ be a clopen subset of $S(f_i)$ with $0\notin E_i$, which contains $v$ if $v\in S(f_i)$.
    Put $f_{i,v}=T_v(f_i1_{E_i})$ and $I=\{i:\alpha_i>0,\ e(\alpha_i)=e(\gamma)\}$.
    Then the rank of $0$ in the support of
    $$
        T_v(f_1*\dots*f_N)-\sum_{i\in I}f_{i,v}*\prod_{j\ne i}f_j
    $$
    is smaller than $\gamma^-$.
\end{lemma}

\begin{proof}
    By (A2) it is enough to consider the rank of $v$ in the support of
    $$
        q=f_1*\dots*f_N-\sum_{i\in I}(f_i1_{E_i})*\prod_{j\ne i}f_j .
    $$
    Let $x\in\prod S(f_i)$ satisfy $\sum x_i=v$ and $r(x)\ge\gamma^-$, where $r(x)=\bigoplus\rk_{f_i}(x_i)$.
    If $\rk_{f_i}(x_i)=\alpha_i$, then $x_i=0$.
    Since $v\ne0$, Lemma \ref{lem:ord} shows that there is exactly one $i$ with $\rk_{f_i}(x_i)<\alpha_i$, and that $i\in I$.
    Therefore $x$ is one of the points $t_i=(0,\dots,0,v,0,\dots,0)$, $i\in I$, with $v$ at the $i$th place.

    Write $f_i=a_i+b_i$, where $a_i=f_i1_{E_i}$ and $b_i=f_i-a_i$.
    In the expansion of $q$ the term with $a_i$ and all $b_j$ for $j\ne i$ cancels for each $i\in I$.
    For each $i\in I$ the only box that could contain $t_i$ is the one corresponding to this cancelled term.
    By (A3) and Proposition \ref{prop:sum}, every remaining product has rank at $v$ smaller than $\gamma^-$.
    The finite union rule gives the same bound for $q$.
\end{proof}

We choose the point simultaneously for the factors of smallest last exponent.
This permits us to work in a single quotient even when the last term of $\gamma$ is a limit ordinal.

\begin{lemma}\label{lem:choice}
    In the notation of Lemma \ref{lem:leibniz}, assume $[f_i]_{\alpha_i}\ne0$ for every $i$ and $\prod_i f_i\in\F_{<\gamma}$.
    There are $d_i\in A_{\alpha_i^-}$ for $i\in I$, at least one nonzero, such that in $A_{\gamma^-}$ we have
    $$
        \sum_{i\in I} d_i\prod_{j\ne i}[f_j]_{\alpha_j}=0.
    $$
    Equal factors of the same grade may be assigned the same $d_i$.
\end{lemma}

\begin{proof}
    Put $\lambda=\omega^{e(\gamma)}$, $b=\prod_i f_i$ and
    $$
        T=\bigcup_{i\in I} S(f_i)^{(\alpha_i^-)},
        \qquad Z=S(b)^{(\gamma^-)} .
    $$
    For each $i\in I$ we have $\alpha_i=\alpha_i^-+\lambda$.
    Thus $0\in T^{(\lambda)}$, whereas $Z^{(\lambda)}=\emptyset$ since $\gamma=\gamma^-+\lambda$.
    The nonempty relatively open set $T\setminus Z$ contains an isolated point $v$ of $T$, necessarily different from $0$.
    For every $i\in I$ we have $\rk_{f_i}(v)\le\alpha_i^-$, with equality for at least one $i$.

    Choose $E_i$ in Lemma \ref{lem:leibniz} small enough that for $i\in I$ it contains no point of $S(f_i)^{(\alpha_i^-)}$ other than possibly $v$.
    If $v\notin S(f_i)$ take $E_i=\emptyset$, and make the same choice of sets for repeated factors.
    Then $f_{i,v}\in\F_{\alpha_i^-}$ for $i\in I$, and $d_i=[f_{i,v}]_{\alpha_i^-}$ is nonzero precisely in the equality case.
    Each term of the sum in Lemma \ref{lem:leibniz} belongs to $\F_{\gamma^-}$.
    Since $v\notin Z$, $T_vb$ has rank at $0$ strictly below $\gamma^-$, as does the difference in that lemma.
    Hence the sum belongs to $\F_{<\gamma^-}$, as required.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:lead}]
    Suppose that a nonzero homogeneous element $x\in A_\alpha$ kills a nonzero homogeneous element, and take $\alpha$ least possible.
    Fix this $x$.
    Since $A_0$ is the scalar field we have $\alpha>0$.
    Choose a nonzero $y\in A_\beta$ of least grade among those killed by \emph{some positive power} of $x$.
    Take $m\ge1$ least with $x^my=0$, so $x^{m-1}y\ne0$.
    This includes the possibility that $x$ is nilpotent, in which case we may take $y=1$.

    Apply Lemma \ref{lem:choice} to $m$ copies of a representative of $x$ and one representative of $y$.
    It gives
    $$
        m\,d_x x^{m-1}y+x^m d_y=0,
    $$
    with at least one of $d_x,d_y$ nonzero, where we omit a term when its factor is not indexed by $I$.
    Every nonzero $d_x$ or $d_y$ has strictly smaller grade than the corresponding factor.
    Multiplication by $x$ gives $x^{m+1}d_y=0$ if the second term is present.
    Minimality of $\beta$ forces $d_y$ to vanish whenever it occurs.
    Thus $d_x\ne0$ and $d_x(x^{m-1}y)=0$ since $K$ has characteristic zero.
    This contradicts the choice of $\alpha$.
\end{proof}

\section{Proofs of the main theorems}

\begin{proof}[Proof of Theorem \ref{thm:point}]
    The estimate \eqref{eq:upper} follows from (A3) and Proposition \ref{prop:sum}.
    Suppose that the maximum is attained only at $(x,y)$, and let $\alpha=\rk_f(x)$, $\beta=\rk_g(y)$.
    Let $E\subset S(f)$ and $F\subset S(g)$ be clopen sets such that $x\in E$, $y\in F$, and all other points of $E$ and $F$ have ranks smaller than $\alpha$ and $\beta$, respectively.
    Let $f'=f1_E$ and $g'=g1_F$.
    The function $f*g-f'*g'$ is a sum of products supported by boxes which do not contain $(x,y)$, so the rank of $z$ in its support is smaller than $\alpha\oplus\beta$.
    On the other hand $T_xf'\in\F_\alpha$ and $T_yg'\in\F_\beta$ have nonzero classes.
    By Theorem \ref{thm:lead} the rank of $0$ in the support of $T_xf'*T_yg'=T_z(f'*g')$ is $\alpha\oplus\beta$.
    Since $f'*g'=f*g-(f*g-f'*g')$, the finite union rule now gives $\rk_{f*g}(z)=\alpha\oplus\beta$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:global}]
    The finite set $\topp f\cup\topp g$ generates a free abelian group of finite rank, since $G$ is torsion-free.
    We choose a linear order on this group which is compatible with addition.
    Let $x$ and $y$ be the greatest elements of $\topp f$ and $\topp g$, and $z=x+y$.
    A pair in $S(f)\times S(g)$ with rank sum at least $h(f)\oplus h(g)$ belongs to $\topp f\times\topp g$, and $(x,y)$ is the only such pair with sum $z$.
    So $\rk_{f*g}(z)=h(f)\oplus h(g)$ by Theorem \ref{thm:point}, and by \eqref{eq:upper} no rank is larger.
    Moreover $\topp(f*g)\subset\topp f+\topp g$.
    For $G=\R$ we use the usual order and its inverse.
\end{proof}

\begin{example}\label{ex:fail}
    Let $t\in G$ have finite order $n>1$ and let $\delta_x$ be the characteristic function of $\{x\}$.
    Then $(\delta_0-\delta_t)*\sum_{j=0}^{n-1}\delta_{jt}=0$.
    In characteristic $p>0$ take the Hahn series $f=\sum_{n\ge1}t^{-1/n}$.
    Then $f^p=\sum_{n\ge1}t^{-p/n}$, so $h(f^p)=h(f)=1$.
    Indeed, each coefficient is a finite sum and the nonconstant $p$-tuples cancel in orbits of length $p$ under cyclic permutation.
\end{example}

\subsection{Finite subgroups and cancellation}

We now prove Theorem \ref{thm:finite}.
First extend scalars to $\overline K$.
The resulting algebra may be identified with the $\overline K$-linear span of $\A$ in the space of functions on $G$.
Indeed, for $u=\sum_i c_i f_i$ with $c_i$ linearly independent over $K$ and $f_i\in\A$, we have
$$
    S(u)=\bigcup_i S(f_i).
$$
This proves injectivity of the identification and (A1).
It also gives (A3) by expanding a product in two such representations.
A clopen piece of the union meets each member in a relatively clopen set, so (A2) holds as well, and the unit is unchanged.
We may therefore work over $\overline K$ until the last step.

Write $P_\chi^H$ when the subgroup needs to be specified.
By (A2), $T_u f=\delta_{-u}*f$.
The character orthogonality relations for the finite abelian group $H$ show that the $P_\chi^H$ are multiplication by pairwise orthogonal idempotents summing to the unit, and that
$$
    T_u P_\chi^H f=\chi(u)P_\chi^H f\qquad(u\in H).
$$
These relations follow by summing geometric series on the cyclic factors of $H$.
Since projection is a finite sum of translates, it cannot increase height.
Consequently
\begin{equation}\label{eq:split}
    h(f)=\max_{\chi\in\widehat H} h(P_\chi^H f).
\end{equation}
For a subgroup $L\subseteq H$ and $\psi=\chi|_L$ we have $P_\chi^H P_\psi^L=P_\chi^H$.

Let $D$ be the torsion subgroup of $G$.
We use $G/D$ only as an abstract group, even when $D$ is dense.
The next lemma separates points of highest rank which have the same image in $G/D$.

\begin{lemma}\label{lem:separate}
    For every $f$ there is a finite subgroup $H_f$ such that whenever $H\supseteq H_f$ is finite and $u=P_\chi^H f\ne0$, we have
    \begin{equation}\label{eq:sep}
        x,x'\in\topp u,\quad x-x'\in D\qquad\Longrightarrow\qquad x-x'\in H.
    \end{equation}
\end{lemma}

\begin{proof}
    For $f=0$ take $H_f=\{0\}$.
    Otherwise proceed by induction on $\alpha=h(f)$.
    Let $L$ be generated by the differences in $D$ of points of $\topp f$.
    This is a finite group because it is generated by finitely many torsion elements.
    For $\psi\in\widehat L$ set $w_\psi=P_\psi^L f$.
    Take $H_f$ to be the sum of $L$ and the finitely many groups $H_{w_\psi}$ given by induction for $h(w_\psi)<\alpha$.

    Let $H,\chi,u$ be as in the statement, and put $w=w_{\chi|_L}$.
    Then $u=P_\chi^H w$, so if $h(w)<\alpha$ we are done by induction.
    Otherwise $\topp w\subseteq\topp f+L$ by the finite union rule.
    In particular, two points of $\topp w$ differing by torsion differ by an element of $L$.
    Since $w$ transforms under $L$ by $\chi|_L$, we have
    $$
        u=\frac{|L|}{|H|}\sum_{s\in H/L}\chi(s)^{-1}T_s w,
    $$
    where one representative $s$ is used for each coset.
    The sets $\topp w-s$ are pairwise disjoint.
    At each point of their union just one summand has rank $\alpha$, so the sum retains that rank there.
    Hence $h(u)=\alpha$ and $\topp u=\topp w+H$.
    This proves \eqref{eq:sep}.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:finite}]
    Take $H_f$ from Lemma \ref{lem:separate}.
    Put $u=P_\chi^H f$ and $w=P_\chi^H g$, so $P_\chi^H(f*g)=u*w$.
    Assume that both $u$ and $w$ are nonzero.
    As in the proof of Theorem \ref{thm:global}, order the finitely generated subgroup of $G/D$ generated by the images of their top sets.
    Choose $x\in\topp u$ and $y\in\topp w$ with greatest images, and set $z=x+y$.

    If $x'\in\topp u$ and $y'\in\topp w$ sum to $z$, their images must be the same as those of $x$ and $y$, respectively.
    By \eqref{eq:sep} we have $x'-x\in H$.
    Conversely the two top sets are $H$-invariant.
    Thus all the pairs of maximal rank sum over $z$ are
    $$
        (x+s,y-s),\qquad s\in H.
    $$
    This is where separation for the first factor alone suffices.

    Choose small clopen neighborhoods $E$ of $x$ in $S(u)$ and $F$ of $y$ in $S(w)$, each containing only one point of highest rank.
    We may make the translates $E+s$ pairwise disjoint and likewise the translates $F-s$.
    Expand the product using these partitions and their remainders.
    By Proposition \ref{prop:sum} all boxes except $(E+s)\times(F-s)$ contribute terms of rank at $z$ strictly less than $h(u)\oplus h(w)$.
    For each of the remaining boxes the contribution is
    $$
        (u1_{E+s})*(w1_{F-s})
        =\chi(s)\chi(-s)\,T_{-s}(u1_E)*T_s(w1_F)
        =(u1_E)*(w1_F).
    $$
    By Theorem \ref{thm:point} this last product has the required rank at $z$.
    The $|H|$ equal contributions retain it in characteristic zero.
    The upper bound follows from \eqref{eq:upper}, and \eqref{eq:split} gives the maximum formula.

    Finally take $H=H_f$ and put
    $$
        e=\sum_{\chi:\,P_\chi^H f=0}P_\chi^H\delta_0.
    $$
    This is an idempotent supported on $H$.
    The rank formula shows that $f*g=0$ precisely when $P_\chi^H g=0$ for every $\chi$ with $P_\chi^H f\ne0$, equivalently $e*g=g$.
    For $K$-valued $f$ the Galois group of the splitting field of $X^{|H|}-1$ over $K$ permutes the terms defining $e$.
    Thus $e$ has coefficients in $K$ and belongs to $\A$ by (A2) and (A4).
\end{proof}

\begin{example}\label{ex:drop}
    In (E1) on $\R\times\Z/2\Z$ let $a$ have mass $2^{-n}$ at $(1/n,0)$ for $n\ge1$ and be zero elsewhere.
    With $s=(0,1)$ put $e_\pm=(\delta_0\pm\delta_s)/2$.
    Then $f=e_+*a+e_-$ and $g=e_++e_-*a$ both have height one, but $f*g=a$ also has height one.
    Their components of height one belong to different characters.
\end{example}

The next corollary shows how the rank of the support restricts algebraic relations.
We write $k\alpha$ for the natural sum of $k$ copies of $\alpha$.

\begin{corollary}\label{cor:poly}
    Let $f,g\in\A$ have infinite supports.
    \begin{enumerate}
        \item If $P$ is a polynomial over $K$ of degree $n\ge1$, then $h(P(f))=n\,h(f)$.
        \item If $G$ is torsion-free and $f$ and $g$ are algebraically dependent over $K$, then $p\,h(f)=q\,h(g)$ for some integers $p,q\ge1$.
        \item If $G$ is torsion-free, $h(f)=\omega^\delta$ and $f=f_1*f_2$, $f_1,f_2\in\A$, then $f_1$ or $f_2$ has finite support.
    \end{enumerate}
\end{corollary}

\begin{proof}
    Use Theorem \ref{thm:finite} with $H=H_f$ and $g=f^{k-1}$.
    For every $\chi$ with $P_\chi f\ne0$, induction gives $h(P_\chi(f^k))=k\,h(P_\chi f)$ for $k\ge1$.
    The other components vanish.
    Taking maxima in \eqref{eq:split} gives $h(f^k)=k\,h(f)$.
    These heights are strictly increasing since $h(f)>0$.
    If the summands of a finite sum have heights with a unique maximum, then this is the height of the sum.
    This gives (1).
    For (2) and (3) apply Theorem \ref{thm:global}.
    In (2) two different monomials $f^kg^l$ and $f^{k'}g^{l'}$ must have the same height.
    By cancellation in Cantor normal forms $(k-k')$ and $(l'-l)$ are nonzero of the same sign, and we obtain the relation.
    In (3) we use $\omega^\delta=h(f_1)\oplus h(f_2)$.
\end{proof}

\section{Generalized power series}

Let $K$ be a field of characteristic zero.
We apply the results to (E3), and we use $bc$ for the product.
First we translate ranks into order types.

\begin{lemma}\label{lem:ot}
    Let $W\subset\R$ be an infinite bounded well-ordered set, let $\alpha=h(\overline W)$ and let $n$ be the number of elements of $\topp\overline W$.
    Then $\alpha\ge1$ and $\omega^\alpha n\le\ot(W)<\omega^\alpha(n+1)$.
    Moreover, $\ot(W)=\omega^\alpha$ if and only if $\topp\overline W=\{\max\overline W\}$ and $\max\overline W\notin W$.
\end{lemma}

\begin{proof}
    The compact well-ordered set $\overline W$ carries the order topology, since the identity map into this Hausdorff topology is a continuous bijection from a compact space.
    So there is an increasing homeomorphism of $\overline W$ onto $[0,\zeta]$ for some ordinal $\zeta$.
    The rank of $\xi\in[0,\zeta]$ is $e(\xi)$ if $\xi>0$, and $0$ if $\xi=0$.
    Indeed, for $\eta>0$ the $\eta$th derivative consists of the nonzero multiples $\omega^\eta\cdot\nu$ in the interval.
    At a successor step one keeps precisely the multiples with limit index $\nu$, and at a limit step the assertion follows from Cantor normal form.
    Hence $\omega^\alpha n\le\zeta<\omega^\alpha(n+1)$, and $\alpha\ge1$ because $\zeta$ is infinite.
    Isolated points of $\overline W$ belong to $W$.
    So the map which assigns to $\xi<\zeta$ the point with number $\xi+1$ is an increasing map of $[0,\zeta)$ into $W$.
    Therefore $\zeta\le\ot(W)\le\zeta+1$, which gives the first assertion.

    If $\ot(W)=\omega^\alpha$, then $\zeta=\omega^\alpha$, so the last point of $\overline W$ is the only point of rank $\alpha$, and it is not in $W$ since $W$ has no greatest element.
    Conversely, if the last point is the only point of rank $\alpha$ and it is not in $W$, then $\zeta=\omega^\alpha$ and $W$ corresponds to a subset of $[0,\zeta)$, so $\ot(W)=\zeta$.
\end{proof}

\begin{corollary}\label{cor:hahn}
    Let $b,c\in K((\R^{\le0}))$ be nonzero.
    \begin{enumerate}
        \item $\deg(b)=h(b)$, and therefore $\deg(bc)=\deg(b)\oplus\deg(c)$.
        \item If $b\notin J$, then $0\in S(b)$ and $v_J(b)=\omega^{\rk_b(0)}$.
        \item Theorem \ref{thm:ber} holds.
            In particular, $J$ is a prime ideal.
    \end{enumerate}
\end{corollary}

\begin{proof}
    (1) If the support is finite, then both numbers are $0$.
    Otherwise we use Lemma \ref{lem:ot}, and then Theorem \ref{thm:global}.

    (2) We have $b\in J$ if and only if $0\notin S(b)$.
    Let $\rho=\rk_b(0)$ for $b\notin J$.
    Then $\rho=0$ if and only if $0$ is isolated in $S(b)$, that is, $b\in J+K$.
    Let $\rho\ge1$.
    If $c-b\in J+K$, the supports agree on some $(x,0)$ and accumulate at $0$.
    Hence $S(c)$ and $S(b)$ coincide near $0$, so $h(c)\ge\rho$ and $\ot(c)\ge\omega^\rho$ by Lemma \ref{lem:ot}.
    Now take $c$ to be the restriction of $b$ to $(x,0)$, where $x<0$ is so close to $0$ that all points of $S(b)\cap[x,0)$ have rank smaller than $\rho$.
    Then $c-b\in J+K$ and $\ot(c)=\omega^\rho$ by Lemma \ref{lem:ot}.

    (3) If $0\notin S(b)$ or $0\notin S(c)$, then $0\notin S(b)+S(c)$, and both sides are zero.
    Otherwise $(0,0)$ is the only pair in $S(b)\times S(c)$ with sum $0$.
    By Theorem \ref{thm:point}, $\rk_{bc}(0)=\rk_b(0)\oplus\rk_c(0)$.
    We use (2) and $\omega^\alpha\odot\omega^\beta=\omega^{\alpha\oplus\beta}$.
\end{proof}

Now we derive Berarducci's criterion for irreducibility.

\begin{corollary}[Berarducci {\cite[Theorem 10.5]{Ber2000}}]\label{cor:irr}
    Let $a\in K((\R^{\le0}))\setminus J$ have order type $\omega^{\omega^\delta}$ for some ordinal $\delta\ge0$.
    Then $a$ and $a+1$ are irreducible in $K((\R^{\le0}))$.
    In particular $1+\sum_{n\ge1}t^{-1/n}$ is irreducible.
\end{corollary}

\begin{proof}
    The support of $a$ has no greatest element, so $0\notin\supp a$.
    Since $0\in S(a)$, it follows that $S(a+1)=S(a)$.
    By Lemma \ref{lem:ot}, $h(a)=\omega^\delta$ and $\topp a=\{\max S(a)\}=\{0\}$.

    Let $bc=a$ or $bc=a+1$.
    By Theorem \ref{thm:global}, $h(b)\oplus h(c)=\omega^\delta$ and $\min\topp b+\min\topp c=0$.
    So one of the heights, say $h(c)$, is $0$.
    Then $\supp c=\topp c$ is finite and, as all exponents are at most $0$, we get $\min\supp c=0$.
    Thus $c$ is a nonzero constant.
    Finally, $a$ and $a+1$ are not units, since $h(a)>0$ and a unit has height $0$ by Theorem \ref{thm:global}.
\end{proof}

The same argument works for other ordered groups when the closures of the supports are compact in the Cauchy completion.
Let $G$ be a densely ordered abelian group and let $G'$ be its Cauchy completion.
We use the order completion $\widetilde G$ with both endpoints adjoined, as in \cite[Definitions 2.4 and 2.10, Lemma 2.11 and Corollary 2.12]{Pit2002}.
Thus $G\subseteq G'\subseteq\widetilde G$, and $G$ is order dense in $\widetilde G$.
All three spaces carry their order topologies.
For $b\in K((G^{\le0}))$ the ideal $J$ and the order value $v_J(b)$ are defined as before.
Let $R$ be the set of all $b\in K((G^{\le0}))$ such that the closure of $\supp b$ in $\widetilde G$ is contained in $G'$.

\begin{corollary}[Pitteloud {\cite[Theorem 4.3]{Pit2002}}]\label{cor:pit}
    The set $R$ is a subring of $K((G^{\le0}))$, and $v_J(bc)=v_J(b)\odot v_J(c)$ for all $b,c\in R$.
\end{corollary}

\begin{proof}
    The order topology of the ordered group $G'$ is induced by $\widetilde G$, by order density.
    Thus the condition defining $R$ is equivalent to compactness of the closure in $G'$.
    Indeed, $\widetilde G$ is compact Hausdorff, so a compact subset of $G'$ is closed in $\widetilde G$.

    Work on the Hausdorff topological group $G'$ with the algebra of Hahn series in $K((G'))$ whose supports have compact closure in $G'$.
    These closures are well-ordered by the decreasing sequence argument of (E3), hence scattered.
    Sums and products have support in a finite union or a sum of compact sets, respectively, and translation and clopen restriction preserve the defining condition.
    This proves admissibility and, on keeping only exponents in $G^{\le0}$, the subring assertion.

    Each nonempty compact closure is order-homeomorphic to an ordinal interval $[0,\zeta]$, so the proof of Lemma \ref{lem:ot} applies to infinite supports.
    For $b\in R\setminus J$ we again have $v_J(b)=\omega^{\rk_b(0)}$.
    In the proof of Corollary \ref{cor:hahn}(2) the cutoff $x$ may be taken in $G$ by density.
    Even for a competitor $c$ outside $R$, the common tail in $(x,0)$ gives the same lower bound on $\ot(c)$ when $\rk_b(0)>0$.
    This tail has order type $\omega^{\rk_b(0)}$ for $x$ sufficiently close to zero, which also identifies the value with Pitteloud's $v_0$ \cite[Definition 3.1]{Pit2002}.
    Now apply Theorem \ref{thm:point} to the unique pair over zero when both series are outside $J$.
    If either is in $J$, so is the product.
\end{proof}

\begin{remark}
    All coefficient sums in these Hahn series arguments are finite.
    No completeness assumption on $K$ is needed.
    For the passage to omnific integers see \cite[Section 12]{Ber2000} and \cite{LiMa2024}.
\end{remark}

\section{Almost periodic functions and sequences}\label{sec:ap}

\subsection{Shifts on the line}

Let $f(t)=\sum_xa_xe^{ixt}$, $\sum|a_x|<\infty$, be an absolutely convergent series with real frequencies, where equal frequencies have been collected.
We write $\spec f$ for the closure of the set of all $x$ with $a_x\ne0$.
By (E1), if $f,g$ are nonzero and $\spec f$ and $\spec g$ are countable and compact, then the rank of $\spec(fg)$ is the natural sum of the ranks of $\spec f$ and $\spec g$, and $\spec P(f)$ has height $n\,h(\spec f)$ for each polynomial of degree $n\ge1$ provided $\spec f$ is infinite.
In the latter case the two heights determine the degree of the polynomial.
As we said in Section \ref{ssec:he}, this is contained in \cite{He2026}.
In general $\spec(fg)$ is smaller than $\spec f+\spec g$.
For example, the frequency $1$ is lost in $(1+e^{it})(1-e^{it})$.
After shifting one factor the full sum is usually retained, with a precise rank at every point.

\begin{proposition}\label{prop:shift}
    Let $f$ and $g$ be as above, with bounded spectra.
    For all $\tau\in\R$ outside a countable set
    $$
        \spec\big(f(t)g(t+\tau)\big)=\spec f+\spec g .
    $$
    If the spectra are countable, then for these $\tau$ the rank of each $z\in\spec f+\spec g$ in $\spec(f(t)g(t+\tau))$ is the maximum of $\rk_{\spec f}(x)\oplus\rk_{\spec g}(y)$ over all $x+y=z$.
\end{proposition}

\begin{proof}
    Let $a_x$ and $b_y$ be the coefficients of $f$ and $g$, and let $D$, $E$ be the sets of their frequencies with nonzero coefficients.
    The coefficient of $f(t)g(t+\tau)$ at $z$ is
    $$
        c_z(\tau)=\sum_{x+y=z}a_xb_ye^{iy\tau}.
    $$
    Since $E$ is bounded, $c_z$ extends to an entire function.
    If $z=x_0+y_0$, $x_0\in D$, $y_0\in E$, then the mean value of $c_z(\tau)e^{-iy_0\tau}$ is $a_{x_0}b_{y_0}\ne0$, so $c_z$ is not identically zero.
    Hence it has countably many zeros.
    The set $D+E$ is countable, so outside a countable set of $\tau$ all the numbers $c_z(\tau)$, $z\in D+E$, are nonzero.
    Then the spectrum of the product is the closure of $D+E$, which is $\overline D+\overline E$ by compactness.
    The second assertion follows from Proposition \ref{prop:sum}.
\end{proof}

\subsection{Products on the integers}

A Bohr almost periodic sequence is a uniform limit on $\Z$ of finite sums of the characters $k\mapsto e^{2\pi i kx}$, with $x\in\R/\Z$.
Write $M$ for the mean over $[-m,m]\cap\Z$ as $m\to\infty$.
For such a sequence $a$ put
$$
    \widehat a(x)=M_k\big(a(k)e^{-2\pi i kx}\big),\qquad
    \spec a=S(\widehat a).
$$
We assume that the \emph{closure} $\spec a$ is countable.
No absolute summability of $\widehat a$ is required.
Write $h(a)=h(\spec a)$, again with $h(0)=-1$.
For $N\ge1$ let $a_{r,N}$ agree with $a$ on $r+N\Z$ and be zero elsewhere.

\begin{theorem}\label{thm:progressions}
    For every Bohr almost periodic sequence $a$ with countable closed spectrum there is an integer $N\ge1$ such that for every such $b$ and every $r\in\Z$,
    $$
        h((ab)_{r,N})=h(a_{r,N})\oplus h(b_{r,N}).
    $$
    The same holds for all multiples of $N$.
    For every $d\ge1$ and $s\in\Z$,
    \begin{equation}\label{eq:arithmetic}
        h\big((a(dk+s))_{k\in\Z}\big)
        =\max_{\substack{0\le r<N\\r\equiv s\pmod{\gcd(d,N)}}} h(a_{r,N}).
    \end{equation}
    In particular, $ab=0$ if and only if on each residue class modulo $N$ at least one of $a,b$ vanishes identically.
    The union of the classes modulo $N$ on which $a$ vanishes is the largest periodic subset of its zero set.
\end{theorem}

\begin{proof}
    We check that the coefficient functions form an admissible algebra on $\R/\Z$.
    The mean exists by uniform approximation.
    Orthogonality on finite sums and passage to the limit give
    $$
        M(|a|^2)=\sum_x|\widehat a(x)|^2,\qquad
        \widehat{ab}(z)=\sum_x\widehat a(x)\widehat b(z-x).
    $$
    Indeed, the coefficient vectors of uniform approximants are Cauchy in $\ell^2$ by the first identity for finite sums, and their coordinate limits are the indicated means.
    The second identity then follows by Cauchy--Schwarz.

    To prove uniqueness, suppose $a$ is nonzero.
    If $|a(k_0)|>2\varepsilon>0$, the translates of $a$ have a finite $\varepsilon$-net of translates, by uniform approximation and compactness of finite products of circles.
    Thus for each $n$ there is an $s$ in a fixed finite set with $|a(k_0+n-s)|>\varepsilon$, by comparing the translates by $n$ and $s$ at $k_0-s$.
    The set where $|a|>\varepsilon$ therefore has bounded gaps, giving $M(|a|^2)>0$.

    A countable compact subset of the circle is scattered, and the product identity gives (A3) and closure under multiplication by Proposition \ref{prop:sum}.
    Addition is handled by finite unions.
    Translation $T_u$ on coefficients corresponds to multiplication by $e^{-2\pi i ku}$, and the constant sequence one supplies the unit.
    To retain a clopen part $E$ of $\spec a$, choose a smooth function $\varphi$ on the circle equal to one on $E$ and zero on the compact complement in $\spec a$.
    Writing $\varphi(x)=\sum_j c_j e^{2\pi i jx}$, we have $\sum_j|c_j|<\infty$ by two integrations by parts.
    The uniformly convergent sum $\sum_j c_j a(k+j)$ is almost periodic with coefficients $\varphi\widehat a$.
    This proves (A2).

    Apply Theorem \ref{thm:finite} to $\widehat a$.
    Its finite subgroup is $\frac1N\Z/\Z$ for some $N$, and the projection for $\chi(u)=e^{-2\pi i ru}$ corresponds to multiplication by $1_{r+N\Z}$.
    This gives the formula and the assertion about zero products.

    Take $b=1_{s+d\Z}$.
    Then $h(b_{r,N})$ is zero when the two classes intersect, and $-1$ otherwise.
    By \eqref{eq:split} the right hand side of \eqref{eq:arithmetic} is therefore $h(a_{s,d})$.
    For $c(k)=a(dk+s)$, uniform approximation shows that $c$ is almost periodic, and taking means gives
    $$
        \widehat{a_{s,d}}(x)=d^{-1}e^{-2\pi i sx}\widehat c(dx).
    $$
    Hence $\spec a_{s,d}$ is the inverse image of $\spec c$ under $x\mapsto dx$, a finite covering map of the circle.
    In particular $\spec c$ is countable.
    A covering preserves point ranks on inverse images, by restricting to a neighborhood on which it is a homeomorphism.
    This proves \eqref{eq:arithmetic}.

    If a periodic set lies in the zero set of $a$, take $b$ to be its indicator, which has finite spectrum.
    On every class modulo $N$ meeting this set, $a$ must vanish identically.
\end{proof}

\begin{example}\label{ex:four}
    Both the passage to lower heights and the distinction between periodic and arbitrary sets of zeros are necessary.
    Put
    $$
        u(k)=\sum_{j\ge2}2^{-j}(1-e^{2\pi i k/j}),\qquad
        a(k)=1_{2\Z}(k)u(k)^2+1_{1+4\Z}(k)u(k).
    $$
    The spectrum of $u$ consists of $0$ and the points $1/j$ modulo one.
    Its only point of height one is $0$, so Theorem \ref{thm:point} gives height two at $0$ for $u^2$, and the upper bound excludes height two elsewhere.
    Masking either sequence by a residue class modulo $d$ gives $d$ distinct top points, since the $d$ translates have distinct top points and nonzero weights.
    Thus the top points for $a$ are $0$ and $1/2$, but the odd part has height one with all four quarter points on top.
    The two steps of Lemma \ref{lem:separate} give $N=4$.
    The heights on the four classes starting with $0$ are $2,1,2,-1$, respectively.
    Since $\operatorname{Re}u(k)>0$ for $k\ne0$ and $u(0)=0$, the zero set is $(3+4\Z)\cup\{0\}$.
    Its largest periodic subset is $3+4\Z$, so every valid modulus is divisible by four.
\end{example}

\end{document}